%% file: qsk-annealed.tex
\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,mathtools}
\usepackage[letterpaper,hmargin=1.05in,vmargin=0.92in]{geometry}
\usepackage[unicode,colorlinks=true,linkcolor=black,citecolor=black,urlcolor=black]{hyperref}
\hypersetup{pdftitle={Quenched and annealed free energies of the quantum Sherrington–Kirkpatrick model beyond β = 1},pdfauthor={Yan Ru Pei},pdfkeywords={quantum spin glass, Sherrington–Kirkpatrick model, transverse field, annealed free energy, second moment method, Parisi formula, de Almeida–Thouless line, computer-assisted proof}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}{Definition}
\theoremstyle{remark}
\newtheorem*{remark}{Remark}
\newcommand{\E}{\mathbb E}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}

\newcommand{\PP}{\mathbb P}
\newcommand{\one}{\mathbf 1}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\chib}{\bar\chi}
\newcommand{\Cond}{\mathrm{Cond}^{+}}
\newcommand{\ann}{\mathrm{ann}}
\newcommand{\op}{\mathrm{op}}
\newcommand{\gibbs}[1]{\langle\!\langle #1\rangle\!\rangle_N}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\artanh}{artanh}
\newcommand{\doi}[1]{\doiparts#1\relax}
\def\doiparts#1/#2\relax{\href{https://doi.org/#1/#2}{doi:\,#1/\allowbreak#2}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\title{Quenched and annealed free energies of the quantum\\Sherrington--Kirkpatrick model beyond \(\beta=1\)}
\author{Yan Ru Pei\\[2pt]\small Independent researcher, USA}
\date{November 20, 2026}
\begin{document}
\maketitle
\begin{abstract}
We study the quantum Sherrington--Kirkpatrick model in a transverse field \(\Gamma>0\) at inverse temperature \(\beta\), without longitudinal field. Leschke, Rothlauf, Ruder and Spitzer proved that its quenched and annealed free energies agree for \(\beta<1\) at every \(\Gamma\). We show that this region extends beyond \(\beta=1\) at every field. We define a threshold \(\beta_2(\Gamma)>1\) by an elementary two-variable inequality and a ratio of two integrals over one Gaussian variable. For \(\beta<\beta_2(\Gamma)\), the quenched and annealed pressures have the same limit, \(N^{-1}\ln Z_N\) converges to it almost surely, and the mean quantum spin-glass order parameter vanishes. Computer-assisted interval bounds give \(\beta_2(1/2)\ge1.030\), \(\beta_2(1)\ge1.096\) and \(\beta_2(3/2)\ge1.157\). In the other direction, using the quantum Parisi formula of Manai and Warzel, we show that the quenched pressure is strictly below the annealed one whenever \(\beta\chi>1\) at every minimiser of the annealed variational problem. Here \(\chi\) is the integrated imaginary-time autocorrelation of the corresponding single-site path measure. In particular a strict gap holds whenever \(\Gamma<\tanh(\beta\Gamma)\), the region in which Manai and Warzel proved instability for the self-overlap-corrected model. Below \(\beta=\sqrt2\) the annealed region therefore contains \((0,\beta_2(\Gamma))\) and is contained in \(\{\beta\chi\le1\}\), where \(\beta\chi=1\) is the transition condition of replica theory; its exact boundary remains open.
\end{abstract}
\input{sec1-introduction}
\input{sec2-results}
\input{sec3-proof-annealed}
\input{sec4-proof-instability}
\input{sec5-certificate}
\appendix
\input{appendix-estimates}
\section*{Data availability}
The programs and outputs behind Theorem~\ref{thm:values}, the independent second implementation, and the scripts and outputs behind the numerical observations of Section~\ref{sec:open} are in the code archive \texttt{qsk-beta2-certificate.zip}, deposited with this paper at \doi{10.5281/zenodo.24396139}.

\input{references}
\end{document}

%% file: sec1-introduction.tex
\section{Introduction}\label{sec:intro}

The quantum Sherrington--Kirkpatrick (SK) model in a transverse field is the random Hamiltonian
\[
 H_N=-\frac1{\sqrt N}\sum_{1\le i<j\le N}g_{ij}\,Z_iZ_j-\Gamma\sum_{i=1}^N X_i
\]
on \((\C^2)^{\otimes N}\). Here \(X_i,Z_i\) are Pauli matrices acting on the \(i\)-th factor, the couplings \(g_{ij}\) are independent standard Gaussian variables, and \(\Gamma>0\) is the transverse field. There is no longitudinal field. At inverse temperature \(\beta>0\) let \(Z_N=\Tr e^{-\beta H_N}\), let \(\langle\cdot\rangle_N=Z_N^{-1}\Tr(\,\cdot\,e^{-\beta H_N})\) be the Gibbs state, and compare the quenched and annealed pressures
\[
 p_N=\frac1N\,\E\ln Z_N,\qquad p_N^{\ann}=\frac1N\ln\E Z_N .
\]
By Jensen's inequality \(p_N\le p_N^{\ann}\).

For \(\Gamma=0\) this is the classical SK model. Aizenman, Lebowitz and Ruelle proved that its quenched and annealed free energies agree for \(\beta<1\) \cite{alr}, and \(\beta=1\) is the critical point of the classical model. Leschke, Rothlauf, Ruder and Spitzer extended the weak-disorder result to the quantum model \cite{lrrs}. For \(\beta<1\) and every \(\Gamma\ge0\), the quenched pressure converges to the annealed one, \(N^{-1}\ln Z_N\) converges to the same limit almost surely, and the quantum spin-glass order parameter \(\E\langle Z_1Z_2\rangle_N^2\) vanishes as \(N\to\infty\) \cite[Theorem~6.3, Corollaries~6.4 and~6.6]{lrrs}. They expressed the annealed limit through a variational problem over kernels on \([0,1]^2\), in which the transverse field enters through a Poisson path measure in imaginary time \cite[Theorem~4.3]{lrrs}. They also showed that the two pressures differ at sufficiently low temperature for every \(\Gamma\), and for every \(\beta>1\) once \(\Gamma\) is sufficiently small \cite[Theorem~2.4 and Remark~3.3(iv)]{lrrs}. The region \(\beta<1\) does not depend on \(\Gamma\), whereas the expected transition temperature decreases as \(\Gamma\) grows. Leschke et al.\ conjectured that their weak-disorder results extend slightly beyond \(\beta=1\) under a field-dependent condition \cite[Section~7]{lrrs}.

The quenched pressure itself is given by the quantum Parisi formula of Manai and Warzel \cite{mw-parisi}; an earlier variational formula was obtained by Adhikari and Brennecke \cite{ab}. Replica-symmetry breaking at low temperature and small transverse field was proved by Leschke, Manai, Ruder and Warzel \cite{lmrw}, and Itoi, Fujiwara and Sakamoto studied instabilities of the replica-symmetric solution of de Almeida--Thouless type \cite{ifs}. For a self-overlap-corrected version of the model, Manai and Warzel determined exactly where the quenched and annealed pressures agree: this happens if and only if \(\Gamma\ge\tanh(\beta\Gamma)\) \cite[Theorem~2.3]{mw-at}. For the original model they remark that the quenched and annealed solutions may differ inside the paramagnetic phase \cite[p.~8]{mw-at}. In a further work they proved absence of replica order when \(\Gamma>4\tanh(\beta\Gamma)\) \cite[Theorem~2.1]{mw-ci}. They noted that this region contains parameters at large \(\beta\) where the quenched and annealed pressures differ \cite[equation~(3.15)]{lrrs}, so that the unconditioned second-moment method cannot give their result there \cite[p.~8]{mw-ci}.

In the replica theory of the model, going back to Bray and Moore \cite{bm}, the paramagnetic phase at zero longitudinal field is described by a self-consistent single-site problem in imaginary time, and the spin-glass transition is where the spin-glass susceptibility diverges \cite[equations~(4), (13), (16) and~(17)]{young}. In the units used here the self-consistency equation is the Euler--Lagrange equation of the annealed variational problem of \cite{lrrs} (see also \cite[Remark~4.4(v)]{lrrs}), and the transition condition reads
\[
 \beta\chi=1,
\]
where \(\chi\in(0,1]\) is the integrated imaginary-time autocorrelation of the self-consistent single-site path measure; see Section~\ref{sec:setting}. At \(\Gamma=0\) one has \(\chi=1\) and the condition reduces to \(\beta=1\). In the present units the replicon criterion of \cite[equations~(13) and~(17)]{young} reads \((\beta\chi)^2=1\), which is this condition. Leschke et al.\ quote from the physics literature the criterion \(\langle\psi_\lambda,1\rangle=1/2\), where \(\psi_\lambda\) is their annealed minimiser and \(1\) the constant kernel \cite[Remark~4.4(v)]{lrrs}; since \(\psi_\lambda\) is \(\beta^2/2\) times the covariance kernel of the self-consistent path measure, it reads \(\beta^2\chi=1\) in the present units. The quantum critical point, where the line reaches zero temperature, lies at \(\Gamma_c=1.51\pm0.01\) \cite[equation~(18)]{young}.

\paragraph{Results.} We prove two results about the annealed region, the set of \(\beta\) at which the quenched and annealed pressures have the same limit.
\begin{itemize}
\item \emph{An explicit annealed region beyond \(\beta=1\).} For every \(\Gamma>0\) there is an explicit \(\beta_2(\Gamma)>1\) such that the quenched and annealed pressures have the same limit for \(\beta<\beta_2(\Gamma)\), with almost sure convergence of \(N^{-1}\ln Z_N\), and the quantum spin-glass order parameter vanishes (Theorem~\ref{thm:annealed} and Proposition~\ref{prop:beyond1}). The threshold is defined by an elementary inequality in two real variables and a ratio of two integrals over one Gaussian variable. Interval arithmetic gives \(\beta_2(1/2)\ge1.030\), \(\beta_2(1)\ge1.096\) and \(\beta_2(3/2)\ge1.157\) (Theorem~\ref{thm:values}).
\item \emph{Instability of the annealed solution.} The quenched pressure is strictly below the annealed one whenever \(\beta\chi>1\) at every minimiser of the annealed variational problem (Theorem~\ref{thm:instability}). Since every minimiser dominates the free path covariance, this holds in particular when \(\Gamma<\tanh(\beta\Gamma)\) (Corollary~\ref{cor:explicit}). This is the instability region of the self-overlap-corrected model in \cite{mw-at}, now for the original model. For \(\beta>1\) it makes the small-field gap of \cite[Remark~3.3(iv)]{lrrs} explicit: the gap holds for every \(\Gamma\) below the positive root of \(\Gamma=\tanh(\beta\Gamma)\). For \(\beta<\sqrt2\) the minimiser is unique, and the part of the annealed region below \(\sqrt2\) is contained in \(\{\beta\chi(\beta,\Gamma)\le1\}\) (Corollary~\ref{cor:unique}).
\end{itemize}

The first result is a second-moment argument at the exponential scale, as in \cite[Section~6]{lrrs}. Our improvement over the Gaussian linearisation used there is to bound the two-replica variational problem with tilted single-site path measures. The bound combines the convexity of \(u\mapsto\cosh\sqrt u\), for the replica cross term; the strong convexity of the annealed functional and the Lipschitz bound on \(\psi\mapsto C_\psi\), both from \cite{lrrs}; and a comparison, through the Griffiths--Kelly--Sherman inequalities, of the annealed single-site measure with the explicitly solvable measure tilted by a constant kernel. The second result is the quantum version of Toninelli's argument for the de Almeida--Thouless line of the classical SK model \cite{toninelli}. Manai and Warzel carried out the corresponding computation for the self-overlap-corrected model \cite[Section~5]{mw-at}. We perform it at an arbitrary tilted path measure and combine it with the Parisi formula of \cite{mw-parisi}.

\paragraph{Organisation.} Section~\ref{sec:results} sets up the path-space notation and states the results, together with what remains open and some numerical observations. Section~\ref{sec:annealed} proves Theorem~\ref{thm:annealed} and Proposition~\ref{prop:beyond1}, Section~\ref{sec:instability} proves Theorem~\ref{thm:instability} and its corollaries, and Section~\ref{sec:certificate} describes the computer-assisted proof of Theorem~\ref{thm:values}. Routine estimates are collected in Appendix~\ref{app:estimates}.

%% file: sec2-results.tex
\section{Setting and main results}\label{sec:results}

\subsection{Imaginary-time paths and the annealed functional}\label{sec:setting}

Throughout, \(\Gamma>0\) and \(\beta>0\), and we write \(a=\beta\Gamma\). Let \(\mathcal D\) be the set of right-continuous functions \(\sigma:[0,1)\to\{-1,1\}\) with finitely many jumps. Let \(\nu\) be the law on \(\mathcal D\) of
\[
 \sigma(t)=s\,(-1)^{n(t)},\qquad t\in[0,1),
\]
where \(n(t)\) counts the points in \([0,t]\) of a Poisson process of rate \(a\) on \([0,1)\) conditioned to have an even number of points, and \(s\) is a uniform sign independent of it. This is, up to the choice of right-continuous paths, the single-site path measure of \cite[p.~3]{mw-parisi} at zero longitudinal field, and the measure \(\langle\cdot\rangle_{\beta b}\) of \cite[Section~2]{lrrs} with \(b=\Gamma\), symmetrised over the initial sign. The measure \(\nu\) is invariant under the flip \(\sigma\mapsto-\sigma\) and under the rotations \(\sigma\mapsto\sigma(\cdot+u\bmod 1)\) of the circle \([0,1)\), because the conditioned Poisson set is rotation invariant and the rotated initial sign \(s(-1)^{n(u)}\) is again uniform and independent of the rotated point set. Its covariance is \cite[equation~(2.13)]{lrrs}
\[
 C_0(t,u)=\E_\nu[\sigma(t)\sigma(u)]=\frac{\cosh(a(1-2|t-u|))}{\cosh a}.
\]
The Poisson--Feynman--Kac representation \cite[equation~(2.1)]{lrrs} expresses the partition function through \(N\) independent paths \(\sigma_1,\dots,\sigma_N\) with law \(\nu\):
\begin{equation}\label{eq:pfk}
 Z_N=(2\cosh a)^N\,\E_{\nu^{\otimes N}}\exp\Big(\frac{\beta}{\sqrt N}\sum_{i<j}g_{ij}\int_0^1\sigma_i(t)\sigma_j(t)\dd t\Big).
\end{equation}

Let \(L^2=L^2([0,1]^2)\), with inner product \(\ip\cdot\cdot\) and norm \(\|\cdot\|\), and write \((\sigma\otimes\hat\sigma)(t,u)=\sigma(t)\hat\sigma(u)\). For \(\psi\in L^2\) put
\[
 \Lambda(\psi)=\ln\E_\nu e^{\ip{\psi}{\sigma\otimes\sigma}},\qquad
 \mathrm d\mu_\psi=e^{\ip{\psi}{\sigma\otimes\sigma}-\Lambda(\psi)}\dd\nu,\qquad
 C_\psi(t,u)=\E_{\mu_\psi}[\sigma(t)\sigma(u)].
\]
The tilted measure \(\mu_\psi\) is flip invariant, so \(C_\psi\) is its covariance kernel. As an integral operator on \(L^2[0,1]\) it is symmetric and positive semidefinite, and its kernel is bounded by \(1\). Write
\[
 x(\psi)=\|C_\psi\|_{\op}\le1,\qquad X=\int_0^1\sigma(t)\dd t,\qquad \chi(\psi)=\E_{\mu_\psi}[X^2]=\ip{\one}{C_\psi\one}\le x(\psi),
\]
where \(\one\) is the constant function. The annealed functional is \cite[equation~(4.24)]{lrrs}
\[
 \Omega(\psi)=\frac{\|\psi\|^2}{\beta^2}-\Lambda(\psi),\qquad \Omega_{\min}=\inf_{\psi\in L^2}\Omega(\psi).
\]
Leschke, Rothlauf, Ruder and Spitzer proved \cite[Theorems~3.1 and~4.3]{lrrs} that
\begin{equation}\label{eq:annealed-limit}
 \lim_{N\to\infty}p_N^{\ann}=\ln(2\cosh\beta\Gamma)-\Omega_{\min},
\end{equation}
that the infimum is attained, and that every minimiser \(\psi\) is continuous, symmetric, solves \(\psi=\tfrac{\beta^2}{2}C_\psi\), and satisfies \(\tfrac{\beta^2}{2}C_0\le\psi\le\tfrac{\beta^2}{2}\) pointwise. For \(\beta<\sqrt2\) the minimiser is unique \cite[Theorem~4.3(d)]{lrrs}. Write \(\mathcal M_\beta\) for the set of minimisers. For \(\beta<\sqrt2\) write \(\psi_\beta\) for the minimiser and \(\chi(\beta,\Gamma)=\chi(\psi_\beta)\). Since \(\Omega\) is invariant under simultaneous rotation of both time arguments, the unique minimiser is rotation invariant, so \(\chi(\beta,\Gamma)=\int_0^1C_{\psi_\beta}(0,t)\dd t\) is the integrated imaginary-time autocorrelation of the self-consistent single-site problem. The static local susceptibility of this single-site problem is \(\beta\chi\).

The threshold below compares \(\chi\) with the same quantity for the constant tilt \(\bar\psi=\frac{\beta^2}{2}\one\), the pointwise upper bound on every minimiser. Let
\[
 \chib(\beta,\Gamma)=\chi(\bar\psi)=\frac{\E_g\big[g^2\sinh R/R\big]}{\E_g[\cosh R]},\qquad R=\beta\sqrt{\Gamma^2+g^2},
\]
where \(g\) is a standard Gaussian variable; the closed form is Lemma~\ref{lem:closed-form}. It satisfies \(\chib<1\).

\begin{definition}\label{def:beta2}
For \(\beta\in(0,\sqrt2)\) and \(c\in[0,1)\), let \(L(w,r)=\ln\big(1+w^2(\cosh r-1)\big)\). Say that \(\Cond(\beta,c)\) holds if
\[
 L(w,r)<\frac{r^2}{2\beta^2}+\Big(\frac2{\beta^2}-1\Big)(w-c)^2\qquad\text{for all }w\in[c,1]\text{ and all }r>0.
\]
Let \(\beta_2(\Gamma)\) be the supremum of all \(\beta_0\in(0,\sqrt2]\) such that \(\Cond(\beta,\chib(\beta,\Gamma))\) holds for every \(\beta\in(0,\beta_0)\).
\end{definition}

By Lemma~\ref{lem:monotone}(a), \(\Cond(\beta,c)\) holds for every \(\beta\le1\), so \(1\le\beta_2(\Gamma)\le\sqrt2\).

\subsection{An explicit annealed region}

The quantum spin-glass order parameter is \(q_N=N^{-2}\sum_{i,j=1}^N\langle Z_iZ_j\rangle_N^2\) (this differs by \(O(1/N)\) from the normalisation of \cite[equation~(6.25)]{lrrs}). It equals the mean squared Hilbert--Schmidt norm of the overlap \(R_N(t,u)=N^{-1}\sum_i\sigma_i(t)\hat\sigma_i(u)\) of two replicas of the paths in \eqref{eq:pfk} \cite[equation~(6.4)]{lrrs}; see Section~\ref{sec:second-moment}.

\begin{theorem}[Annealed region]\label{thm:annealed}
Let \(\Gamma>0\) and \(0<\beta<\beta_2(\Gamma)\). Then:
\begin{enumerate}
\item[(i)] \(\lim_N p_N=\lim_N p_N^{\ann}=\ln(2\cosh\beta\Gamma)-\Omega(\psi_\beta)\), and \(N^{-1}\ln Z_N\) converges to the same limit almost surely;
\item[(ii)] \(\lim_N\E\,q_N=0\); equivalently, \(\lim_N\E\langle Z_1Z_2\rangle_N^2=0\).
\end{enumerate}
\end{theorem}

\begin{proposition}\label{prop:beyond1}
\(\beta_2(\Gamma)>1\) for every \(\Gamma>0\).
\end{proposition}

\begin{theorem}[Computer-assisted values]\label{thm:values}
\(\beta_2(1/2)\ge1.030\), \(\beta_2(1)\ge1.096\) and \(\beta_2(3/2)\ge1.157\). Moreover \(\beta_2(1/10)\ge1.0012\), \(\beta_2(1/4)\ge1.0079\), \(\beta_2(2)\ge1.198\) and \(\beta_2(3)\ge1.240\).
\end{theorem}

The proof of Theorem~\ref{thm:values} verifies \(\Cond\) with rigorous interval arithmetic; see Section~\ref{sec:certificate}. Together with Theorem~\ref{thm:annealed}, the critical value
\[
 \beta_c(\Gamma)=\sup\{\beta_0>0:\ \lim_N(p_N^{\ann}-p_N)=0\text{ for all }\beta<\beta_0\}
\]
satisfies \(\beta_c(\Gamma)\ge\beta_2(\Gamma)>1\) for every \(\Gamma>0\); for example \(\beta_c(1)\ge1.096\). To our knowledge, the identity of the quenched and annealed limits was previously known only for \(\beta<1\) \cite[Theorem~6.3]{lrrs}. Leschke et al.\ conjectured that their weak-disorder results \cite[equations~(6.14), (6.20) and~(6.26)]{lrrs} remain true under the \(b\)-dependent condition \(\beta v<1/m\), where in their notation \(v=1\), \(b=\Gamma\) and \(m=\tanh(\beta b)/(\beta b)\) \cite[Section~7 and equation~(2.14)]{lrrs}; in the present units this condition reads \(\Gamma>\tanh(\beta\Gamma)\). Theorem~\ref{thm:annealed} proves the conjectured statements on the part \(\beta<\beta_2(\Gamma)\) of that region, and Corollary~\ref{cor:explicit} below gives a strict gap on the complementary region \(\Gamma<\tanh(\beta\Gamma)\).

\begin{remark}
Theorem~\ref{thm:annealed} is a second-moment argument. The threshold \(\beta_2\) is where our upper bound on the two-replica functional (Proposition~\ref{prop:two-replica}) stops certifying that its maximum is attained only at \(r=0\). Here \(w^2\) bounds the product of the operator norms of the two tilted covariances, and \(r\) is the size of the replica cross term. Numerically, for the seven fields of Theorem~\ref{thm:values}, \(\Cond\) fails first at the corner \(w=1\). There the bound is limited by the Lipschitz bound on \(\psi\mapsto C_\psi\) together with the strong convexity of \(\Omega\), not by the bound on the cross term.
\end{remark}

\subsection{Instability of the annealed solution}

The limit of \(p_N\) exists for all \(\beta,\Gamma\) by the Parisi formula of Manai and Warzel \cite[Theorem~2.1]{mw-parisi}, and the limit of \(p_N^{\ann}\) by \eqref{eq:annealed-limit}.

\begin{theorem}[Instability]\label{thm:instability}
Let \(\Gamma>0\) and \(\beta>0\). If \(\beta\chi(\psi)>1\) for every \(\psi\in\mathcal M_\beta\), then
\[
 \lim_N p_N<\lim_N p_N^{\ann}.
\]
\end{theorem}

\begin{corollary}\label{cor:explicit}
If \(\Gamma<\tanh(\beta\Gamma)\), that is, if \(\Gamma<1\) and \(\beta>\artanh(\Gamma)/\Gamma\), then \(\lim_N p_N<\lim_N p_N^{\ann}\).
\end{corollary}

\begin{corollary}\label{cor:unique}
If \(\beta<\sqrt2\) and \(\beta\chi(\beta,\Gamma)>1\), then \(\lim_N p_N<\lim_N p_N^{\ann}\). Consequently,
\[
 (0,\beta_2(\Gamma))\subset\{\beta\in(0,\sqrt2):\ \lim_N(p_N^{\ann}-p_N)=0\}\subset\{\beta\in(0,\sqrt2):\ \beta\chi(\beta,\Gamma)\le1\}.
\]
\end{corollary}

\begin{remark}\leavevmode
\begin{enumerate}
\item For the self-overlap-corrected model, the annealed computation uses the free path measure \(\nu\), whose integrated autocorrelation is \(\chi(0)=\ip{\one}{C_0\one}=\tanh(a)/a\) \cite[equation~(2.14)]{lrrs}. The corrected model's line \(\Gamma=\tanh(\beta\Gamma)\) \cite[Theorem~2.3]{mw-at} is therefore \(\beta\chi(0)=1\). Every annealed minimiser of the original model has \(C_\psi\ge C_0\) pointwise, hence \(\chi(\psi)\ge\chi(0)\), and Corollary~\ref{cor:explicit} follows from Theorem~\ref{thm:instability}.
\item For \(\Gamma<1\), Corollary~\ref{cor:explicit} bounds the annealed region: \(\beta_c(\Gamma)\le\artanh(\Gamma)/\Gamma\). At \(\Gamma=1/2\) this gives \(1.030\le\beta_c(1/2)\le1.0987\).
\item Theorem~\ref{thm:instability} assumes neither uniqueness nor nondegeneracy of the annealed minimiser, only the sign condition at every minimiser.
\end{enumerate}
\end{remark}

\subsection{What remains open}\label{sec:open}

\paragraph{The line.} In the replica picture, for \(\Gamma\) below the quantum critical point, the annealed region is exactly \(\{\beta:\beta\chi\le1\}\), with \(\chi\) evaluated on the paramagnetic solution. The numerical observations below suggest an exception in a narrow window just below the quantum critical point. Corollary~\ref{cor:unique} proves one inclusion for \(\beta<\sqrt2\). The converse, that the quenched and annealed pressures agree up to \(\beta\chi=1\), remains open at every \(\Gamma>0\). Theorem~\ref{thm:annealed} reaches \(\beta_2(\Gamma)\), which lies between \(1\) and the line, where the line exists. We expect that reaching the line requires a second moment conditioned on the self-overlap, in the spirit of Manai and Warzel's treatment of the corrected model \cite[Section~4]{mw-at}.

\paragraph{The gap for \(\Gamma\ge1\).} Above the quantum critical point there is no glass line, but the annealed region still ends at finite \(\beta\): the two pressures differ at sufficiently low temperature for every \(\Gamma\) \cite[Theorem~2.4 and Remark~3.3(iv)]{lrrs}. For \(\Gamma\ge1\), Corollary~\ref{cor:explicit} is empty: the free-measure bound \(\chi(\psi)\ge\tanh(\beta\Gamma)/(\beta\Gamma)\) behind it gives only \(\beta\chi\ge\tanh(\beta\Gamma)/\Gamma\), which is below \(1\). We therefore obtain no explicit strict-gap region for \(\Gamma\ge1\) beyond the low-temperature region of \cite[Theorem~2.4]{lrrs}. A rigorous lower bound \(\beta\chi(\psi)>1\) at the annealed minimisers would give one through Theorem~\ref{thm:instability}.

\paragraph{Numerical observations (not used in any proof).} We solved the fixed-point equation \(\psi=\frac{\beta^2}{2}C_\psi\) numerically among rotation-invariant kernels \(\psi(t,u)=\psi(t-u\bmod 1)\), replacing \(\nu\) by its Trotter discretisation with \(M\) time slices and enumerating exactly all \(2^{M-1}\) slice configurations with a fixed first spin (the flip symmetry gives the rest), for \(M\le22\). The scripts and outputs are part of the code archive described in Section~\ref{sec:certificate}.
\begin{itemize}
\item On the paramagnetic branch, continued from small \(\beta\), the condition \(\beta\chi=1\) is reached at \(\beta\approx1.061\) for \(\Gamma=1/2\) and at \(\beta\approx1.346\) for \(\Gamma=1\) (\(M=22\)). This is consistent with the phase boundary computed by Young \cite[Figure~2]{young}. At \(\Gamma=1/2\), Theorem~\ref{thm:values} and Corollary~\ref{cor:explicit} give the rigorous bracket \(1.030\le\beta_c(1/2)\le1.0987\).
\item For \(1.4\le\Gamma\le1.55\) a second solution appears (at \(\Gamma=1.4\) only for \(M\ge14\)), obtained by continuation downward in \(\beta\) from the constant tilt. Its value of \(\Omega\) drops below that of the paramagnetic branch at a point \(\beta_1(\Gamma)\) between \(3.8\) and \(4.4\) (\(M=12\) to \(18\); the value increases slowly with \(M\)). At \(\beta_1\) the new solution has \(\beta\chi\) between \(2.6\) and \(3.6\).
\item At \(\Gamma=1.45\) the paramagnetic branch reaches \(\beta\chi=1\) first, at \(\beta\approx3.31\) (\(M=20\)), below \(\beta_1\approx4.1\) (\(M=18\)). At \(\Gamma=1.5\) the discretisation does not resolve the crossing \(\beta\chi=1\): it moves from \(\beta\approx4.19\) (\(M=18\)) to \(\beta\approx4.40\) (\(M=20\)) and has increased with every increase of \(M\) (on the \(\beta\)-grid of the branch computation it is \(3.45\), \(3.75\), \(4.0\), \(4.2\) for \(M=12,14,16,18\)), while \(\beta_1\) stays between \(4.0\) and \(4.25\). Moreover \(\Gamma=1.5\) is within \(0.01\) of the quantum critical point \(\Gamma_c=1.51\pm0.01\) \cite[equation~(18)]{young}, where the transition temperature tends to zero.
\end{itemize}
For \(\Gamma\le1.5\), at every \(M\) for which both quantities were computed (\(M\le18\)), the paramagnetic branch still reaches \(\beta\chi=1\) before \(\beta_1\), also at \(\Gamma=1.5\) (\(4.19\) against \(4.25\) at \(M=18\)). At \(\Gamma=1.55\), above \(\Gamma_c\), the order is reversed at every computed \(M\): at \(\beta_1\), between \(4.1\) and \(4.4\), the paramagnetic branch still has \(\beta\chi<1\). At \(\Gamma=1.5\), however, the crossing grows quickly with \(M\) while \(\beta_1\) grows slowly. Extrapolating this trend in \(M\), and comparing \(\beta_1\) with the phase boundary of \cite[Figure~2]{young}, suggests that in a window just below the quantum critical point, roughly \(\Gamma\in(1.47,1.51)\), the computed branch with the lower value of \(\Omega\) changes discontinuously, from the paramagnetic branch to the second one, at \(\beta_1\) before \(\beta\chi=1\) is reached on the paramagnetic branch. This rests on the extrapolation and on the physical phase boundary, not on the computed values directly, and the lower end \(1.47\) is only a rough estimate. If the picture is right, the annealed region ends in this window at a first-order point inside the paramagnetic phase, in line with the remark of Manai and Warzel that the quenched and annealed solutions may differ there \cite[p.~8]{mw-at}. Theorem~\ref{thm:instability} would then give a strict gap beyond that point, because the new minimiser has \(\beta\chi>1\), and the boundary of the annealed region would not be the line \(\beta\chi=1\) there. We have not attempted to make these observations rigorous.

%% file: sec3-proof-annealed.tex
\section{Proof of the annealed region}\label{sec:annealed}

\subsection{The second moment}\label{sec:second-moment}

For paths \(\sigma=(\sigma_1,\dots,\sigma_N)\in\mathcal D^N\) let
\[
 h_N(\sigma)=\frac{\beta}{\sqrt N}\sum_{i<j}g_{ij}\int_0^1\sigma_i(t)\sigma_j(t)\dd t,
\]
so that \(Z_N=(2\cosh a)^N\E_{\nu^{\otimes N}}e^{h_N(\sigma)}\) by \eqref{eq:pfk}. The duplicated path Gibbs measure is
\[
 \gibbs{G}=Z_N^{-2}(2\cosh a)^{2N}\,\E_{\nu^{\otimes 2N}}\big[e^{h_N(\sigma)+h_N(\hat\sigma)}G(\sigma,\hat\sigma)\big]
\]
for bounded measurable \(G\) on \(\mathcal D^{2N}\). Write \(Q_N=N^{-1}\sum_i\sigma_i\otimes\sigma_i\), \(\hat Q_N=N^{-1}\sum_i\hat\sigma_i\otimes\hat\sigma_i\) and \(R_N=N^{-1}\sum_i\sigma_i\otimes\hat\sigma_i\), all in \(L^2\). By \cite[equation~(6.4)]{lrrs}, \(\gibbs{\int_0^1\!\int_0^1\sigma_i(t)\sigma_j(t)\hat\sigma_i(u)\hat\sigma_j(u)\dd t\dd u}=\langle Z_iZ_j\rangle_N^2\). Summing over \(i,j\) gives
\begin{equation}\label{eq:qN}
 \gibbs{\|R_N\|^2}=q_N=\frac1N+\frac1{N^2}\sum_{i\ne j}\langle Z_iZ_j\rangle_N^2,
 \qquad \E\gibbs{\|R_N\|^2}=\frac1N+\Big(1-\frac1N\Big)\E\langle Z_1Z_2\rangle_N^2,
\end{equation}
the last identity by exchangeability. This proves the equivalence of the two forms of Theorem~\ref{thm:annealed}(ii).

\begin{lemma}[Moments]\label{lem:moments}
For \(\vartheta\ge0\) let \(F_\vartheta(\varphi_1,\varphi_2,\varphi_3)=\frac{\beta^2}4(\|\varphi_1\|^2+\|\varphi_2\|^2)+\frac{\vartheta\beta^2}2\|\varphi_3\|^2\). Then
\begin{align*}
 \E Z_N&=(2\cosh a)^Ne^{-\beta^2/4}\,\E_{\nu^{\otimes N}}\exp\Big(\frac{N\beta^2}4\|Q_N\|^2\Big),\\
 M_N(\vartheta)&:=\E\Big[Z_N^2\,\gibbs{e^{N(\vartheta-1)\beta^2\|R_N\|^2/2}}\Big]=(2\cosh a)^{2N}e^{-\beta^2}\,\E_{\nu^{\otimes2N}}\exp\big(NF_\vartheta(Q_N,\hat Q_N,R_N)\big).
\end{align*}
\end{lemma}

\begin{proof}
Given the paths, \(h_N(\sigma)+h_N(\hat\sigma)\) is a centred Gaussian variable with variance
\[
 \frac{\beta^2}N\sum_{i<j}\Big(\int\sigma_i\sigma_j+\int\hat\sigma_i\hat\sigma_j\Big)^2
 =\frac{\beta^2}{2}\Big(N\|Q_N\|^2+N\|\hat Q_N\|^2+2N\|R_N\|^2-4\Big),
\]
because \(\sum_{i,j}(\int\sigma_i\sigma_j)^2=N^2\|Q_N\|^2\), \(\sum_{i,j}(\int\sigma_i\sigma_j)(\int\hat\sigma_i\hat\sigma_j)=N^2\|R_N\|^2\), and the diagonal terms contribute \(N\) each. Averaging \(e^{h_N(\sigma)+h_N(\hat\sigma)}\) over the couplings, multiplying by \(e^{N(\vartheta-1)\beta^2\|R_N\|^2/2}\) and using Fubini gives the second identity. The first is the one-replica version of the same computation. These identities are \cite[equations~(2.7), (2.10) and~(6.6)--(6.7)]{lrrs} in the present notation.
\end{proof}

\subsection{An upper bound for the exponential rate}

The second moment is an exponential moment of a quadratic function of an empirical mean of bounded independent vectors in a Hilbert space. Leschke et al.\ obtain the first moment through Cram\'er's theorem in the weak topology and Varadhan's lemma \cite[proof of Theorem~4.3]{lrrs}. For the upper bound needed here we use the following self-contained estimate, proved in Appendix~\ref{app:laplace}. It avoids the weak topology, in which \(\|\cdot\|^2\) is not continuous.

\begin{lemma}[Laplace upper bound]\label{lem:laplace}
Let \(H_0\) be a separable Hilbert space, \(H=H_0^3\), and let \(Y,Y_1,Y_2,\dots\) be independent, identically distributed \(H\)-valued random variables with \(\|Y\|\le\bar y\). Let \(F(y)=\sum_{\ell=1}^3\alpha_\ell\|y_\ell\|^2\) with \(\alpha_\ell>0\), and \(\Lambda_Y(\theta)=\ln\E e^{\ip\theta Y}\). Then, with \(\bar Y_N=N^{-1}\sum_{i\le N}Y_i\),
\[
 \limsup_{N\to\infty}\frac1N\ln\E e^{NF(\bar Y_N)}\le\sup_{\theta\in H}\Big[\Lambda_Y(\theta)-\sum_{\ell=1}^3\frac{\|\theta_\ell\|^2}{4\alpha_\ell}\Big].
\]
\end{lemma}

Apply Lemma~\ref{lem:laplace} with \(H_0=L^2\), \(Y_i=(\sigma_i\otimes\sigma_i,\hat\sigma_i\otimes\hat\sigma_i,\sigma_i\otimes\hat\sigma_i)\) under \(\nu^{\otimes2N}\), \(\bar y=\sqrt3\), and \(\alpha=(\beta^2/4,\beta^2/4,\vartheta\beta^2/2)\). By Lemma~\ref{lem:moments}, for \(\vartheta>0\),
\begin{equation}\label{eq:rate}
 \limsup_{N\to\infty}\frac1N\ln M_N(\vartheta)\le2\ln(2\cosh a)+\sup_{(L^2)^3}\Phi^{(\vartheta)},
\end{equation}
\[
 \Phi^{(\vartheta)}(\psi_1,\psi_2,\rho)=\ln\E_{\nu\otimes\nu}e^{\ip{\psi_1}{\sigma\otimes\sigma}+\ip{\psi_2}{\hat\sigma\otimes\hat\sigma}+\ip{\rho}{\sigma\otimes\hat\sigma}}-\frac{\|\psi_1\|^2}{\beta^2}-\frac{\|\psi_2\|^2}{\beta^2}-\frac{\|\rho\|^2}{2\vartheta\beta^2}.
\]
Here and below \(\sigma,\hat\sigma\) denote two independent paths.

\subsection{Tilted measures and the cross term}

\begin{lemma}[Factorisation and cross term]\label{lem:cross}
For \(\psi_1,\psi_2,\rho\in L^2\),
\[
 \Phi^{(\vartheta)}(\psi_1,\psi_2,\rho)=-\Omega(\psi_1)-\Omega(\psi_2)+\ln\E_{\mu_{\psi_1}\otimes\mu_{\psi_2}}e^{\ip{\rho}{\sigma\otimes\hat\sigma}}-\frac{\|\rho\|^2}{2\vartheta\beta^2},
\]
and, with \(r=\|\rho\|\),
\[
 \ln\E_{\mu_{\psi_1}\otimes\mu_{\psi_2}}e^{\ip{\rho}{\sigma\otimes\hat\sigma}}\le\ln\big(1+x(\psi_1)\,x(\psi_2)\,(\cosh r-1)\big).
\]
\end{lemma}

\begin{proof}
The identity follows from \(e^{\ip{\psi_1}{\sigma\otimes\sigma}+\ip{\psi_2}{\hat\sigma\otimes\hat\sigma}}=e^{\Lambda(\psi_1)+\Lambda(\psi_2)}\,\mathrm d(\mu_{\psi_1}\otimes\mu_{\psi_2})/\mathrm d(\nu\otimes\nu)\). For the bound let \(W=\ip{\rho}{\sigma\otimes\hat\sigma}\) under \(\mu_{\psi_1}\otimes\mu_{\psi_2}\). The flip \(\hat\sigma\mapsto-\hat\sigma\) preserves \(\mu_{\psi_2}\) and maps \(W\) to \(-W\), so \(\E e^W=\E\cosh W\). Moreover \(|W|\le\int\!\!\int|\rho|\le r\). The function \(u\mapsto\cosh\sqrt u=\sum_ku^k/(2k)!\) is convex on \([0,\infty)\), hence \(\cosh\sqrt u\le1+(u/r^2)(\cosh r-1)\) for \(u\in[0,r^2]\) and \(r>0\), and
\[
 \E\cosh W\le1+\frac{\E W^2}{r^2}(\cosh r-1).
\]
By Fubini, \(\E W^2=\ip{\rho}{(C_{\psi_1}\otimes C_{\psi_2})\rho}\le x(\psi_1)x(\psi_2)r^2\), since the tensor product of two bounded positive semidefinite operators has norm \(x(\psi_1)x(\psi_2)\). The case \(r=0\) is trivial.
\end{proof}

\subsection{The annealed functional}

We use the following properties, all from \cite{lrrs}; there \(\lambda=\beta^2/4\), \(v=1\) and \(b=\Gamma\).

\begin{lemma}[Leschke, Rothlauf, Ruder, Spitzer]\label{lem:lrrs}
Let \(\psi,\varphi\in L^2\).
\begin{enumerate}
\item[(a)] \(|\Lambda(\psi)|\le\|\psi\|\) (for the lower bound, \(\Lambda(\psi)\ge\ip{\psi}{C_0}\) by Jensen's inequality, and \(0<C_0\le1\)), and \(\Lambda\) is convex and weakly sequentially continuous \cite[Lemma~4.1(a),(c),(d)]{lrrs}.
\item[(b)] \(\Lambda\) is G\^ateaux differentiable with derivative \(C_\psi\) \cite[Lemma~4.1(c),(d), equations~(4.7) and~(4.11)]{lrrs}, and \(\|C_\psi-C_\varphi\|\le\|\psi-\varphi\|\) \cite[Lemma~4.1(e), equation~(4.12)]{lrrs}. If \(\psi\ge0\) pointwise, then \(C_\psi\ge C_0\) pointwise \cite[equation~(4.8)]{lrrs}.
\item[(c)] \(\Omega'(\psi)=2\psi/\beta^2-C_\psi\) is the Fr\'echet gradient of \(\Omega\), and \(\ip{\Omega'(\psi)-\Omega'(\varphi)}{\psi-\varphi}\ge(2/\beta^2-1)\|\psi-\varphi\|^2\) \cite[proof of Theorem~4.3(c) and Remark~4.4(iii), equation~(4.28)]{lrrs}.
\end{enumerate}
\end{lemma}

\begin{lemma}[Strong convexity]\label{lem:strong}
If \(\beta<\sqrt2\), then \(\Omega(\psi)-\Omega_{\min}\ge\kappa\|\psi-\psi_\beta\|^2\) for every \(\psi\in L^2\), with \(\kappa=\frac12(2/\beta^2-1)\).
\end{lemma}

\begin{proof}
Let \(\varphi=\psi_\beta\), so \(\Omega'(\varphi)=0\). Put \(\psi_s=\varphi+s(\psi-\varphi)\) and \(f(s)=\Omega(\psi_s)\). Then \(f'(s)=\ip{\Omega'(\psi_s)}{\psi-\varphi}\), and Lemma~\ref{lem:lrrs}(c) applied to \((\psi_s,\varphi)\) gives \(f'(s)-f'(0)\ge(2/\beta^2-1)s\|\psi-\varphi\|^2\). Since \(f'(0)=0\), integrating over \(s\in[0,1]\) gives \(f(1)-f(0)\ge\kappa\|\psi-\varphi\|^2\).
\end{proof}

\subsection{A ferromagnetic comparison}

The next lemma gives the Griffiths--Kelly--Sherman (GKS) inequalities \cite{griffiths,ks,ginibre} for tilted path measures. Leschke et al.\ prove a GKS-type inequality for the free measure \(\nu\) \cite[equation~(4.13) and Appendix~A]{lrrs}; for tilted measures we use a time discretisation, carried out in Appendix~\ref{app:gks}.

\begin{lemma}[GKS inequalities for tilted paths]\label{lem:gks}
Let \(\psi\ge0\) be continuous on \([0,1]^2\). For all \(t_1,\dots,t_4\in[0,1)\),
\[
 \E_{\mu_\psi}[\sigma(t_1)\sigma(t_2)]\ge0,\qquad
 \E_{\mu_\psi}[\sigma(t_1)\sigma(t_2)\sigma(t_3)\sigma(t_4)]\ge\E_{\mu_\psi}[\sigma(t_1)\sigma(t_2)]\,\E_{\mu_\psi}[\sigma(t_3)\sigma(t_4)].
\]
\end{lemma}

The constant tilt is explicitly solvable. The following closed form is proved in Appendix~\ref{app:closed-form}, from the single-spin case of the Feynman--Kac representation \cite[Remark~B.2(iv), equation~(B.11)]{lrrs}.

\begin{lemma}[Constant tilt]\label{lem:closed-form}
For \(\theta\in\R\), \(\E_\nu e^{\theta X}=\cosh\sqrt{a^2+\theta^2}/\cosh a\). Consequently \(\chib(\beta,\Gamma)=\E_g[g^2\sinh R/R]/\E_g[\cosh R]\) with \(R=\beta\sqrt{\Gamma^2+g^2}\). The function \(\chib(\cdot,\Gamma)\) is continuous, and \(\chib<1\).
\end{lemma}

\begin{lemma}[Comparison]\label{lem:comparison}
Let \(\psi_*\in\mathcal M_\beta\) be an annealed minimiser. Then \(0<C_0\le C_{\psi_*}\le C_{\bar\psi}\) pointwise and \(x(\psi_*)\le\chib(\beta,\Gamma)\). Consequently \(x(\psi)\le\min\{1,\chib(\beta,\Gamma)+\|\psi-\psi_*\|\}\) for every \(\psi\in L^2\).
\end{lemma}

\begin{proof}
By \cite[Theorem~4.3(c)]{lrrs}, \(\psi_*\) is continuous and \(\frac{\beta^2}2C_0\le\psi_*\le\frac{\beta^2}2\). The lower bound \(C_{\psi_*}\ge C_0>0\) is Lemma~\ref{lem:lrrs}(b). For the upper bound let \(\eta=\bar\psi-\psi_*\ge0\) and \(\psi_s=\psi_*+s\eta\ge0\) for \(s\in[0,1]\). For fixed \(t,t'\), the function \(f(s)=\E_{\mu_{\psi_s}}[\sigma(t)\sigma(t')]\) is differentiable, the integrands being bounded, and
\[
 f'(s)=\int_0^1\!\!\int_0^1\eta(u,v)\Big(\E_{\mu_{\psi_s}}[\sigma(t)\sigma(t')\sigma(u)\sigma(v)]-\E_{\mu_{\psi_s}}[\sigma(t)\sigma(t')]\,\E_{\mu_{\psi_s}}[\sigma(u)\sigma(v)]\Big)\dd u\dd v\ge0
\]
by Lemma~\ref{lem:gks}. Hence \(C_{\psi_*}\le C_{\bar\psi}\) pointwise. For a symmetric kernel \(K\ge0\), the Schur test gives \(\|K\|_{\op}\le\sup_t\int_0^1K(t,u)\dd u\). Therefore
\[
 x(\psi_*)\le\sup_t\int_0^1C_{\psi_*}(t,u)\dd u\le\sup_t\int_0^1C_{\bar\psi}(t,u)\dd u=\chib(\beta,\Gamma).
\]
The last equality holds because \(\mu_{\bar\psi}\) has density proportional to \(e^{\beta^2X^2/2}\) with respect to \(\nu\), and \(X\) is invariant under rotations of the circle. So \(\mu_{\bar\psi}\) is rotation invariant, and \(\int_0^1C_{\bar\psi}(t,u)\dd u=\E_{\mu_{\bar\psi}}[\sigma(t)X]\) does not depend on \(t\); integrating over \(t\) identifies it with \(\E_{\mu_{\bar\psi}}X^2=\chib\). Finally, by Lemma~\ref{lem:lrrs}(b) and \(\|\cdot\|_{\op}\le\|\cdot\|\),
\(x(\psi)\le x(\psi_*)+\|C_\psi-C_{\psi_*}\|\le\chib+\|\psi-\psi_*\|\), and \(x(\psi)\le1\) always.
\end{proof}

The proof does not use rotation invariance of \(\psi_*\).

\subsection{The two-replica functional}

\begin{proposition}\label{prop:two-replica}
Let \(\beta<\sqrt2\), \(c=\chib(\beta,\Gamma)\) and \(k=2/\beta^2-1\). For \(\vartheta\ge1\) let
\[
 \Psi_\vartheta=\sup_{w\in[c,1],\ r\ge0}\Big[L(w,r)-\frac{r^2}{2\vartheta\beta^2}-k(w-c)^2\Big].
\]
Then \(\sup\Phi^{(\vartheta)}+2\Omega_{\min}\le\Psi_\vartheta\). If \(\Cond(\beta,c)\) holds, then \(\Psi_1=0\) and \(\sup\Phi^{(1)}=-2\Omega_{\min}\).
\end{proposition}

\begin{proof}
Fix \(\psi_1,\psi_2,\rho\in L^2\) and put \(d_i=\|\psi_i-\psi_\beta\|\), \(\tilde x_i=\min\{1,c+d_i\}\in[c,1]\) and \(r=\|\rho\|\). By Lemma~\ref{lem:comparison}, \(x(\psi_i)\le\tilde x_i\). By Lemma~\ref{lem:strong}, \(\Omega(\psi_i)\ge\Omega_{\min}+\kappa d_i^2\ge\Omega_{\min}+\kappa(\tilde x_i-c)^2\), since \(0\le\tilde x_i-c\le d_i\). With Lemma~\ref{lem:cross} this gives
\[
 \Phi^{(\vartheta)}(\psi_1,\psi_2,\rho)+2\Omega_{\min}\le\ln\big(1+\tilde x_1\tilde x_2(\cosh r-1)\big)-\frac{r^2}{2\vartheta\beta^2}-\kappa\big[(\tilde x_1-c)^2+(\tilde x_2-c)^2\big].
\]
Let \(w=\sqrt{\tilde x_1\tilde x_2}\in[c,1]\). By the arithmetic--geometric mean inequality, \(0\le w-c\le\frac12[(\tilde x_1-c)+(\tilde x_2-c)]\), so \((w-c)^2\le\frac12[(\tilde x_1-c)^2+(\tilde x_2-c)^2]\) and the bracket is at least \(2\kappa(w-c)^2=k(w-c)^2\). This proves the first claim. Under \(\Cond(\beta,c)\), the expression in \(\Psi_1\) is negative for \(r>0\) and equals \(-k(w-c)^2\le0\) at \(r=0\), so \(\Psi_1=0\). The choice \(\psi_1=\psi_2=\psi_\beta\), \(\rho=0\) shows \(\sup\Phi^{(1)}\ge-2\Omega_{\min}\).
\end{proof}

\subsection{Proof of Theorem~\ref{thm:annealed}}

The passage from the second moment to the quenched pressure is standard \cite[Section~6]{lrrs}; at the exponential scale it reads as follows, and is proved in Appendix~\ref{app:pz}.

\begin{lemma}\label{lem:pz}
Let \(A=\lim_N p_N^{\ann}\). If \(\limsup_N N^{-1}\ln\E Z_N^2\le2A\), then \(\lim_Np_N=A\).
\end{lemma}

\begin{proof}[Proof of Theorem~\ref{thm:annealed}]
Let \(0<\beta<\beta_2(\Gamma)\). By Definition~\ref{def:beta2}, \(\beta<\sqrt2\) and \(\Cond(\beta,\chib(\beta,\Gamma))\) holds.

(i) Since \(M_N(1)=\E Z_N^2\), the bound \eqref{eq:rate} with \(\vartheta=1\), Proposition~\ref{prop:two-replica} and \eqref{eq:annealed-limit} give
\[
 \limsup_N\frac1N\ln\E Z_N^2\le2\ln(2\cosh a)-2\Omega_{\min}=2\lim_Np_N^{\ann}.
\]
Lemma~\ref{lem:pz} gives \(\lim_Np_N=\lim_Np_N^{\ann}\). By the concentration inequality \cite[Lemma~C.2, equation~(C.2)]{lrrs},
\(\PP(|\ln Z_N-\E\ln Z_N|>N\delta)\le2e^{-N\delta^2/(2\beta^2)}\) for every \(\delta>0\), and the Borel--Cantelli lemma gives almost sure convergence, as in \cite[Corollary~6.6]{lrrs}.

(ii) Let \(\vartheta>1\). Jensen's inequality, first for \(\gibbs\cdot\) and then for \(\E\), gives
\[
 \ln M_N(\vartheta)\ge2\,\E\ln Z_N+\frac{N(\vartheta-1)\beta^2}2\,\E\gibbs{\|R_N\|^2},
\]
as in \cite[equation~(6.21)]{lrrs}. Together with \eqref{eq:rate}, Proposition~\ref{prop:two-replica} and part (i),
\[
 \frac{(\vartheta-1)\beta^2}2\,\limsup_N\E\gibbs{\|R_N\|^2}\le\sup\Phi^{(\vartheta)}+2\Omega_{\min}\le\Psi_\vartheta.
\]
We show that \(\Psi_\vartheta\) is small for \(\vartheta\) close to \(1\). Let \(c=\chib(\beta,\Gamma)\), \(k=2/\beta^2-1\), \(B(w,r)=L(w,r)-r^2/(2\beta^2)-k(w-c)^2\), and fix \(\delta\in(0,4\beta^2)\). For \(1<\vartheta\le2\) the expression in \(\Psi_\vartheta\) equals \(B(w,r)+(1-1/\vartheta)r^2/(2\beta^2)\).
\begin{itemize}
\item For \(r\ge4\beta^2\): \(L(w,r)\le\ln\cosh r<r\le r^2/(2\vartheta\beta^2)\), so the expression is negative.
\item On the compact set \([c,1]\times[\delta,4\beta^2]\), \(B\) is continuous and negative by \(\Cond(\beta,c)\), so \(B\le-\eta_\delta<0\) there, and the expression is negative once \((1-1/\vartheta)\,8\beta^2<\eta_\delta\).
\item For \(0\le r\le\delta\): \(B\le0\), so the expression is at most \((1-1/\vartheta)\delta^2/(2\beta^2)\).
\end{itemize}
Hence \(\Psi_\vartheta\le(1-1/\vartheta)\delta^2/(2\beta^2)\) for \(\vartheta>1\) close to \(1\), and \(\limsup_N\E\gibbs{\|R_N\|^2}\le\delta^2/(\vartheta\beta^4)\). Letting \(\delta\downarrow0\) and using \eqref{eq:qN} completes the proof.
\end{proof}

The strictness in \(\Cond\) is used only in part (ii).

\subsection{Proof of Proposition~\ref{prop:beyond1}}

\begin{lemma}[Monotone reduction]\label{lem:monotone}\leavevmode
\begin{enumerate}
\item[(a)] \(\Cond(\beta,c)\) holds for every \(\beta\in(0,1]\) and every \(c\in[0,1)\).
\item[(b)] If \(\beta\le\beta_0<\sqrt2\), \(c\le c_*<1\) and \(\Cond(\beta_0,c_*)\) holds, then \(\Cond(\beta,c)\) holds.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) For \(r>0\), \(L(w,r)\le L(1,r)=\ln\cosh r<r^2/2\le r^2/(2\beta^2)\).
(b) Let \(k=2/\beta^2-1\ge k_0=2/\beta_0^2-1>0\). For \(w\in[c_*,1]\),
\(L(w,r)<r^2/(2\beta_0^2)+k_0(w-c_*)^2\le r^2/(2\beta^2)+k(w-c)^2\), since \(0\le w-c_*\le w-c\). For \(w\in[c,c_*)\), \(L(w,r)\le L(c_*,r)<r^2/(2\beta_0^2)\le r^2/(2\beta^2)+k(w-c)^2\).
\end{proof}

Hence, to show \(\beta_2(\Gamma)\ge\beta_0\) it suffices to cover \([1,\beta_0]\) by intervals \([\beta_{\rm lo},\beta_{\rm hi}]\) such that \(\Cond(\beta_{\rm hi},c)\) holds for some \(c\ge\max_{[\beta_{\rm lo},\beta_{\rm hi}]}\chib(\cdot,\Gamma)\).

\begin{proof}[Proof of Proposition~\ref{prop:beyond1}]
Let \(c_0=\max_{\beta\in[1,5/4]}\chib(\beta,\Gamma)\), which is \(<1\) by Lemma~\ref{lem:closed-form}, and \(w_1=(1+c_0)/2\). By Lemma~\ref{lem:monotone} it suffices to find \(\beta_0\in(1,5/4]\) such that \(\Cond(\beta_0,c_0)\) holds.

\emph{Small \(w\).} For \(v\in(0,1)\) the function \(\rho_v(r)=\ln(1+v(\cosh r-1))/(r^2/2)\) is continuous on \((0,\infty)\), tends to \(v\) as \(r\downarrow0\) and to \(0\) as \(r\to\infty\), and satisfies \(\rho_v(r)<\ln\cosh(r)/(r^2/2)<1\). Hence \(\tau_v:=\sup_{r>0}\rho_v(r)<1\). For \(w\in[c_0,w_1]\) and \(r>0\), \(L(w,r)\le L(w_1,r)\le\tau_{w_1^2}\,r^2/2<r^2/(2\beta_0^2)\), provided \(\beta_0^2<1/\tau_{w_1^2}\).

\emph{Large \(w\).} For \(w\in[w_1,1]\), \(L(w,r)\le\ln\cosh r\). If \(r\ge2\beta_0^2\), then \(\ln\cosh r<r\le r^2/(2\beta_0^2)\). If \(0<r<2\beta_0^2\), then \(\ln\cosh r-r^2/(2\beta_0^2)<\frac{r^2}2(1-\beta_0^{-2})<2\beta_0^2(\beta_0^2-1)\). Since \((2/\beta_0^2-1)(w-c_0)^2\ge(2/\beta_0^2-1)(1-c_0)^2/4\), the condition holds on \([w_1,1]\) provided \(2\beta_0^2(\beta_0^2-1)\le(2/\beta_0^2-1)(1-c_0)^2/4\).

As \(\beta_0\downarrow1\), the left side of the last proviso tends to \(0\) and its right side to \((1-c_0)^2/4>0\), while \(1<1/\tau_{w_1^2}\). Both provisos therefore hold for some \(\beta_0\in(1,5/4]\).
\end{proof}

%% file: sec4-proof-instability.tex
\section{Proof of the instability}\label{sec:instability}

\subsection{The quantum Parisi formula}

We use the Parisi formula of Manai and Warzel \cite{mw-parisi} for the quenched pressure; locators refer to arXiv version~1. Let \(S_2\) be the real Hilbert space of hermitian Hilbert--Schmidt operators on \(L^2[0,1]\), identified with their symmetric kernels in \(L^2\) \cite[p.~4]{mw-parisi}, so that \(\|x\|_2=\|\hat x\|\) and \(\ip{\xi}{x\xi}=\ip{\hat x}{\xi\otimes\xi}\) for a kernel \(\hat x\). Let \(S_2^+\) be its cone of positive semidefinite elements, and let \(\mathcal D_{\rm MW}\subset S_2^+\) be the set of positive semidefinite integral operators whose kernels take values in \([-1,1]\) \cite[p.~5]{mw-parisi}. We need the following facts.

\begin{enumerate}
\item[(P1)] \emph{Parisi functional} \cite[equations~(1.16)--(1.19) and Remarks~1.4]{mw-parisi}. Let \(\pi\) be a nondecreasing step function from \([0,1]\) to \(\mathcal D_{\rm MW}\) with \(\pi(0)=0\), and \(x\in S_2\). The Parisi functional \(\mathcal P(\pi,x)\) is defined by a recursion over the steps of \(\pi\), driven by Gaussian fields whose covariance increments are \(\mathrm d\zeta(\pi(m_j))-\mathrm d\zeta(\pi(m_{j-1}))\), plus the term \(\frac12\int_0^1\theta(\pi(m))\dd m\). For the quantum SK model \cite[p.~10]{mw-parisi}, \(\zeta(\varrho)=\frac{\beta^2}2\|\varrho\|_2^2\), so \(\mathrm d\zeta(\varrho)=\beta^2\varrho\), \(\theta(\varrho)=\ip{\mathrm d\zeta(\varrho)}{\varrho}-\zeta(\varrho)=\frac{\beta^2}2\|\varrho\|_2^2\), and \(\frac12\zeta^*(2x)=\|x\|_2^2/\beta^2\).
\item[(P2)] \emph{Annealed functional} \cite[Proposition~1.6(2) and p.~10]{mw-parisi}. For \(\pi=0\), \(\mathcal P(0,x)=\ln\int e^{\ip\xi{x\xi}}\nu(\mathrm d\xi)=\Lambda(\hat x)\), and \(F(x):=\inf_\pi\mathcal P(\pi,x)\le\mathcal P(0,x)\).
\item[(P3)] \emph{Lipschitz property} \cite[Corollary~2.4]{mw-parisi}. \(F\) is \(1\)-Lipschitz on \(S_2\).
\item[(P4)] \emph{Parisi formula} \cite[Theorem~2.1]{mw-parisi}. \(\lim_NN^{-1}\E\ln Z_N^{\rm MW}=\sup_{x\in S_2^+}\big[F(x)-\|x\|_2^2/\beta^2\big]\).
\end{enumerate}

\emph{Normalisation.} In \cite{mw-parisi} the Hamiltonian is \(H_N^{\rm MW}=U(Z_1,\dots,Z_N)-\beta\Gamma\sum_iX_i\) at zero longitudinal field, with a centred Gaussian process \(U\) satisfying \(\E[U(\sigma)U(\sigma')]=N\hat\zeta(N^{-1}\sigma\cdot\sigma')\), and \(\hat\zeta(u)=\frac{\beta^2}2u^2\) for the quantum SK model. One realisation is \(U(\sigma)=\frac{\beta}{\sqrt{2N}}\sum_{j,k}g'_{jk}\sigma_j\sigma_k\) with independent standard Gaussian \(g'_{jk}\) over ordered pairs. Its diagonal part \(\frac{\beta}{\sqrt{2N}}\sum_jg'_{jj}\) does not depend on \(\sigma\) and has mean zero, and the variables \((g'_{jk}+g'_{kj})/\sqrt2\), \(j<k\), are independent standard Gaussians. Hence \(\E\ln\Tr e^{-H_N^{\rm MW}}=\E\ln Z_N\). By the trace identity \(\Tr e^{-H_N^{\rm MW}}=(2\cosh\beta\Gamma)^NZ_N^{\rm MW}\) \cite[p.~4]{mw-parisi}, (P4) becomes
\begin{equation}\label{eq:Q}
 Q:=\lim_Np_N-\ln(2\cosh\beta\Gamma)=\sup_{x\in S_2^+}\Big[F(x)-\frac{\|x\|_2^2}{\beta^2}\Big].
\end{equation}
On the annealed side, \eqref{eq:annealed-limit} gives
\begin{equation}\label{eq:Astar}
 A^*:=\lim_Np_N^{\ann}-\ln(2\cosh\beta\Gamma)=-\Omega_{\min}=\sup_{x\in S_2^+}\Big[\Lambda(\hat x)-\frac{\|x\|_2^2}{\beta^2}\Big],
\end{equation}
because every minimiser \(\psi\in\mathcal M_\beta\) equals \(\frac{\beta^2}2C_\psi\), the kernel of a positive semidefinite operator, so the supremum over \(L^2\) is attained in \(S_2^+\), exactly at \(\mathcal M_\beta\). In particular \(Q\le A^*\) by (P2). Below we identify \(x\in S_2^+\) with its kernel and write \(\mu_x\), \(\chi(x)\) for \(\mu_{\hat x}\), \(\chi(\hat x)\). This \(x\) follows \cite{mw-parisi} and is unrelated to the operator norm \(x(\psi)\) of Section~\ref{sec:setting}.

\subsection{A one-step perturbation}

The following computation is the quantum analogue of Toninelli's argument \cite{toninelli}. For the free path measure and the self-overlap-corrected model it is carried out in \cite[Section~5]{mw-at}; here it is done at an arbitrary tilted measure \(\mu_x\).

\begin{lemma}\label{lem:one-step}
Let \(x\in S_2^+\) with \(\beta\chi(x)>1\). Then \(F(x)<\mathcal P(0,x)\).
\end{lemma}

\begin{proof}
For \(0<s\le\min\{1,\beta\}\) let \(\varepsilon=s^2/\beta^2\in(0,1]\) and let \(\pi_s\) be the one-step path equal to \(0\) on \([0,\frac12)\) and to \(q=\varepsilon\,|\one\rangle\langle\one|\) on \([\frac12,1]\). Its kernel is the constant \(\varepsilon\in(0,1]\), so \(q\in\mathcal D_{\rm MW}\). In the recursion (P1) with a single jump at \(m_1=\frac12\), the first Gaussian field has covariance \(\mathrm d\zeta(q)=\beta^2q\), so \(\ip\xi{w_1}=sg\int_0^1\xi\) with \(g\) a standard Gaussian, and the second field vanishes. Since \(\ip\xi{q\xi}=\varepsilon X^2\) and \(\frac12\beta^2\varepsilon=s^2/2\),
\[
 X_1(g)=\ln\int e^{\ip\xi{x\xi}+sgX-s^2X^2/2}\,\nu(\mathrm d\xi)=\Lambda(\hat x)+\ln Y(g),\qquad Y(g)=\E_{\mu_x}e^{sgX-s^2X^2/2},
\]
with \(X=\int_0^1\xi\) as before. The weight \(m_1=\frac12\) gives \(X_0=2\ln\E_ge^{X_1/2}\), in agreement with the cascade form \cite[equation~(1.21)]{mw-parisi}, and \(\frac12\int_0^1\theta(\pi_s(m))\dd m=\frac14\cdot\frac{\beta^2}2\varepsilon^2=\frac{s^4}{8\beta^2}\). Hence
\[
 \mathcal P(\pi_s,x)=\Lambda(\hat x)+2\ln\E_g\sqrt{Y(g)}+\frac{s^4}{8\beta^2}.
\]

Let \(\Delta=Y-1\ge-1\). The measure \(\mu_x\) is flip invariant, so the odd moments of \(X\) vanish. The generating function \(e^{tg-t^2/2}=\sum_nt^n\mathrm{He}_n(g)/n!\) of the Hermite polynomials and \(|X|\le1\) give
\[
 \Delta=\sum_{n\ge2,\ n\text{ even}}\frac{s^n\,\E_{\mu_x}[X^n]}{n!}\,\mathrm{He}_n(g),
 \quad\E_g\Delta=0,\quad
 \E_g\Delta^2=\sum_{n\ge2,\ n\text{ even}}\frac{s^{2n}(\E_{\mu_x}X^n)^2}{n!}\ge\frac{s^4\chi(x)^2}2,
\]
by orthogonality, \(\E[\mathrm{He}_n\mathrm{He}_m]=n!\,\delta_{nm}\). By flip invariance again, \(\Delta=\E_{\mu_x}V(sX)\) with \(V(t)=\cosh(tg)e^{-t^2/2}-1\). Since \(\cosh y-1\le\frac{y^2}2\cosh y\) and \(0\le1-e^{-u}\le u\), we have \(-t^2/2\le V(t)\le\frac{t^2g^2}2\cosh(tg)\), hence \(|V(t)|\le\frac{t^2}2(1+g^2)\cosh(tg)\). For \(|t|\le s\le1\) this gives \(|\Delta|\le\frac{s^2}2(1+g^2)\cosh g\) and \(\E_g|\Delta|^3\le C_1s^6\), where \(C_1=\frac18\E[(1+g^2)^3\cosh^3g]<\infty\).

For \(z\ge-1\), \(\sqrt{1+z}\le1+\frac z2-\frac{z^2}8+\frac{z^3}{16}\): the fourth derivative of \(\sqrt{1+z}\) is negative, so the Lagrange remainder is nonpositive. With \(\ln y\le y-1\),
\[
 2\ln\E_g\sqrt Y\le2\big(\E_g\sqrt{1+\Delta}-1\big)\le-\frac{\E_g\Delta^2}4+\frac{\E_g|\Delta|^3}8\le-\frac{s^4\chi(x)^2}8+\frac{C_1s^6}8.
\]
Therefore
\[
 F(x)-\mathcal P(0,x)\le\mathcal P(\pi_s,x)-\Lambda(\hat x)\le\frac{s^4}8\Big(\frac1{\beta^2}-\chi(x)^2\Big)+\frac{C_1s^6}8,
\]
which is negative for small \(s>0\) because \(\beta\chi(x)>1\).
\end{proof}

At \(x=0\) one has \(\chi(0)=\tanh(a)/a\), and the coefficient \(\frac18(\beta^{-2}-\chi^2)\) changes sign exactly on the line \(\Gamma=\tanh(\beta\Gamma)\) of \cite[Theorem~2.3]{mw-at}.

\subsection{Near-minimisers of the annealed functional}

\begin{lemma}\label{lem:compact}
If \(x_n\in S_2^+\) and \(\Lambda(\hat x_n)-\|x_n\|_2^2/\beta^2\to A^*\), then a subsequence converges in \(S_2\) to some \(\bar x\in\mathcal M_\beta\).
\end{lemma}

\begin{proof}
Since \(\Omega(0)=0\), \(A^*\ge0\). By Lemma~\ref{lem:lrrs}(a), \(\Lambda(\hat x_n)\le\|x_n\|_2\), so eventually \(\|x_n\|_2^2/\beta^2\le\|x_n\|_2+1\) and the sequence is bounded. Extract a weakly convergent subsequence \(x_n\rightharpoonup\bar x\). The cone \(S_2^+\) is closed and convex, hence weakly closed, so \(\bar x\in S_2^+\). By weak sequential continuity of \(\Lambda\) (Lemma~\ref{lem:lrrs}(a)) and \(\|\bar x\|_2\le\liminf\|x_n\|_2\),
\(\Lambda(\hat{\bar x})-\|\bar x\|_2^2/\beta^2\ge A^*\), so \(\bar x\in\mathcal M_\beta\) by \eqref{eq:Astar}. Then \(\|x_n\|_2^2=\beta^2(\Lambda(\hat x_n)-\Lambda(\hat{\bar x}))+\|\bar x\|_2^2+o(1)\to\|\bar x\|_2^2\), and weak convergence together with convergence of norms gives norm convergence.
\end{proof}

\subsection{Proofs of Theorem~\ref{thm:instability} and its corollaries}

\begin{proof}[Proof of Theorem~\ref{thm:instability}]
We know \(Q\le A^*\). Suppose \(Q=A^*\), and take \(x_n\in S_2^+\) with \(F(x_n)-\|x_n\|_2^2/\beta^2\to Q\). Since \(F\le\Lambda\) by (P2), also \(\Lambda(\hat x_n)-\|x_n\|_2^2/\beta^2\to A^*\). By Lemma~\ref{lem:compact}, along a subsequence \(x_n\to\bar x\in\mathcal M_\beta\) in norm. By (P3),
\[
 F(\bar x)-\frac{\|\bar x\|_2^2}{\beta^2}=\lim_n\Big(F(x_n)-\frac{\|x_n\|_2^2}{\beta^2}\Big)=Q=A^*=\Lambda(\hat{\bar x})-\frac{\|\bar x\|_2^2}{\beta^2},
\]
so \(F(\bar x)=\mathcal P(0,\bar x)\). This contradicts Lemma~\ref{lem:one-step}, because \(\beta\chi(\bar x)>1\) by hypothesis. Hence \(Q<A^*\), which is the claim by \eqref{eq:Q} and \eqref{eq:Astar}.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:explicit}]
Every \(\psi\in\mathcal M_\beta\) satisfies \(\psi\ge\frac{\beta^2}2C_0\ge0\) \cite[Theorem~4.3(c)]{lrrs}, hence \(C_\psi\ge C_0\) pointwise by Lemma~\ref{lem:lrrs}(b), and
\[
 \chi(\psi)=\ip{\one}{C_\psi\one}\ge\ip{\one}{C_0\one}=\frac{\tanh a}{a}
\]
\cite[equation~(2.14)]{lrrs}. Thus \(\beta\chi(\psi)\ge\tanh(\beta\Gamma)/\Gamma>1\) when \(\Gamma<\tanh(\beta\Gamma)\), and Theorem~\ref{thm:instability} applies. Since \(\tanh<1\), the condition forces \(\Gamma<1\), and then it is equivalent to \(\beta>\artanh(\Gamma)/\Gamma\) because \(\beta\mapsto\tanh(\beta\Gamma)\) is increasing.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:unique}]
For \(\beta<\sqrt2\) the set \(\mathcal M_\beta\) is the single point \(\psi_\beta\) \cite[Theorem~4.3(d)]{lrrs}, so Theorem~\ref{thm:instability} applies. The inclusions follow from Theorem~\ref{thm:annealed} and the first statement.
\end{proof}

%% file: sec5-certificate.tex
\section{The computer-assisted bounds}\label{sec:certificate}

By Lemma~\ref{lem:monotone}, Theorem~\ref{thm:values} follows once, for each listed pair \((\Gamma,\beta_0)\), the interval \([1,\beta_0]\) is covered by finitely many pieces \([\beta_{\rm lo},\beta_{\rm hi}]\) such that, for some rational \(c<1\),
\begin{equation}\label{eq:piece}
 c\ge\max_{\beta\in[\beta_{\rm lo},\beta_{\rm hi}]}\chib(\beta,\Gamma)\qquad\text{and}\qquad\Cond(\beta_{\rm hi},c)\text{ holds}.
\end{equation}
We verify \eqref{eq:piece} by a computer program using exact rational arithmetic and outward-rounded interval arithmetic. The program, its outputs and an independent second implementation are in the code archive \texttt{qsk-beta2-certificate.zip}, deposited with this paper at \doi{10.5281/zenodo.24396139}.

\paragraph{Upper bound for \(\chib\).} By Lemma~\ref{lem:closed-form}, \(\chib=\mathcal N(\beta)/\mathcal D(\beta)\) with
\[
 \mathcal N(\beta)=\sum_{n\ge0}\frac{\beta^{2n}\,\E[g^2(\Gamma^2+g^2)^n]}{(2n+1)!},\qquad
 \mathcal D(\beta)=\sum_{n\ge0}\frac{\beta^{2n}\,\E[(\Gamma^2+g^2)^n]}{(2n)!}.
\]
Both are power series in \(\beta^2\) with nonnegative coefficients, hence increasing in \(\beta\), so \(\chib\le\mathcal N(\beta_{\rm hi})/\mathcal D(\beta_{\rm lo})\) on \([\beta_{\rm lo},\beta_{\rm hi}]\). For rational \(\Gamma^2\) the coefficients are rational, from the Gaussian moments \(\E g^{2k}=(2k-1)!!\) and the binomial expansion. The program sums them exactly to \(n=70\). For the lower bound on \(\mathcal D\) it drops the tail. For the upper bound on \(\mathcal N\) it bounds the tail through \(\E[g^2(\Gamma^2+g^2)^n]\le\E(\Gamma^2+g^2)^{n+1}\le2^n(\Gamma^{2n+2}+(2n+1)!!)\), which reduces it to tails of \(\sum z^n/(2n+1)!\) and \(\sum z^n/n!\), bounded by geometric series. The quotient is rounded up to a dyadic rational \(c\).

\paragraph{Verification of \(\Cond(\beta,c)\).} Let \(k=2/\beta^2-1\). For \(r\ge4>2\beta^2\) the condition holds analytically, since \(L(w,r)\le\ln\cosh r<r\le r^2/(2\beta^2)\). The rectangle \([c,1]\times[0,4]\) is covered by adaptively bisected boxes \([w_a,w_b]\times[r_a,r_b]\), and each box is accepted by one of two tests.
\begin{itemize}
\item If \(r_a>0\): \(L\) is increasing in \(w\) and in \(r\), and the right-hand side of \(\Cond\) is increasing in \(r\) and in \(w\ge c\). It therefore suffices that an upper enclosure of \(L(w_b,r_b)\) be strictly below a lower enclosure of \(r_a^2/(2\beta^2)+k(w_a-c)^2\).
\item If \(r_a=0\): for \(r>0\), \(L(w,r)<w^2(\cosh r-1)=\frac{w^2r^2}2S(r)\) with \(S(r)=(\sinh(r/2)/(r/2))^2\) increasing. With \(A\) an upper enclosure of \(\frac12w_b^2S(r_b)-1/(2\beta^2)\), it suffices that \(A\le0\), or that \(Ar_b^2\le k(w_a-c)^2\).
\end{itemize}
Transcendental functions are evaluated in interval arithmetic with outward rounding at \(120\) bits (\texttt{mpmath.iv}). Floating-point values are used only to choose which side of a box to bisect, which does not affect correctness. The \(\beta\)-interval \([1,\beta_0]\) starts as \(16\) pieces, and a piece is bisected when its check fails.

\paragraph{Results.} All checks pass:
\begin{center}
\begin{tabular}{cccccc}
\(\Gamma\) & \(\beta_0\) & \(\beta\)-pieces & boxes & largest \(c\) & time (s)\\\hline
\(1/10\) & \(2503/2500\) & 16 & 827\,044 & 0.99783 & 37.5\\
\(1/4\) & \(10079/10000\) & 19 & 833\,699 & 0.98667 & 37.5\\
\(1/2\) & \(103/100\) & 19 & 169\,726 & 0.94918 & 7.4\\
\(1\) & \(137/125\) & 18 & 47\,158 & 0.82827 & 2.1\\
\(3/2\) & \(1157/1000\) & 19 & 38\,831 & 0.69232 & 1.7\\
\(2\) & \(599/500\) & 21 & 48\,386 & 0.57342 & 2.2\\
\(3\) & \(31/25\) & 22 & 59\,824 & 0.40729 & 2.7
\end{tabular}
\end{center}
In decimal, these values of \(\beta_0\) are \(1.0012\), \(1.0079\), \(1.030\), \(1.096\), \(1.157\), \(1.198\) and \(1.240\), which proves Theorem~\ref{thm:values}.

\paragraph{Independent implementation.} A second program, written separately, organises the check of \(\Cond\) differently. It eliminates \(w\) analytically: \(h(w)=\ln(1+w^2U)-k(w-c)^2\) satisfies \(h''\le1/(4c^2)-2k\) on \([c,1]\) for every \(U\ge0\), so \(h\) is concave there when \(8c^2k>1\) and its maximum is bounded by a tangent line. Otherwise it splits \([c,1]\) with a local concavity test. Apart from these splits of \([c,1]\), which occur for \(\Gamma=2,3\), only \(r\) is subdivided; \(r\ge2\beta^2\) is handled analytically. A closed-form bound covers \(r\in(0,1/20]\), and adaptive intervals cover \(r\in[1/20,2\beta^2]\). Its bound on \(\chib\) uses a partial sum to \(n=60\) with its own tail estimate, rounded up to \(10^{-12}\), and its interval arithmetic runs at \(113\) bits. It confirms all seven values with different \(\beta\)-covers (\(4\) to \(9\) pieces) and a smallest certified margin of \(2\times10^{-11}\) at \(\Gamma=1/4\).

\paragraph{Sharpness of the method.} The values are close to the largest the method can reach: floating-point estimates of \(\beta_2(\Gamma)\) (\texttt{numerics/binding\_point.py}) exceed each certified value by less than \(10^{-3}\), and at \(\Gamma=1/2\) the first program fails for \(\beta_0=10303/10000\) (\texttt{negative\_control.jsonl}). Near \(\beta_2\) the binding constraint is at the corner \(w=1\), with \(r\) between about \(0.1\) (\(\Gamma=1/10\)) and \(1.3\) (\(\Gamma=3\)).

\paragraph{Code archive.} The archive \texttt{qsk-beta2-certificate.zip} contains the following files.
\begin{itemize}
\item \texttt{certify\_beta2.py}: the program described above;
\item \texttt{certify\_main.jsonl}: its output for \(\Gamma=1/2,1,3/2\);
\item \texttt{certify\_extra.jsonl}: its output for the four further values;
\item \texttt{negative\_control.jsonl}: its output for \(\Gamma=1/2\), \(\beta_0=10303/10000\);
\item \texttt{independent\_check.py}: the second implementation;
\item \texttt{independent\_check.jsonl}: its output for all seven values;
\item \texttt{numerics/}: non-rigorous computations and their outputs;
\item \texttt{README.md}: the commands that reproduce every output.
\end{itemize}
The folder \texttt{numerics} holds the computations behind the numerical observations of Section~\ref{sec:open} and the remarks on the binding point. The programs need Python~3 and \texttt{mpmath}; the numerical scripts also use \texttt{numpy} and \texttt{scipy}.

%% file: appendix-estimates.tex
\section{Routine estimates}\label{app:estimates}

\subsection{Proof of Lemma~\ref{lem:laplace}}\label{app:laplace}

Let \(V_0\subset H_0\) be finite-dimensional, \(P\) the orthogonal projection of \(H\) onto \(V=V_0^3\), acting componentwise, and \(\alpha^*=\max_\ell\alpha_\ell\). Fix \(p>1\) and \(q=p/(p-1)\).

\emph{Projection.} Since \(P\) acts componentwise, \(F(y)=F(Py)+F((1-P)y)\). By convexity of \(\|\cdot\|^2\), \(F((1-P)\bar Y_N)\le\alpha^*N^{-1}\sum_i\|(1-P)Y_i\|^2\). H\"older's inequality and independence give
\[
 \E e^{NF(\bar Y_N)}\le\big(\E e^{pNF(P\bar Y_N)}\big)^{1/p}\big(\E e^{q\alpha^*\|(1-P)Y\|^2}\big)^{N/q}.
\]

\emph{Finite dimension.} The function \(G=pF\) is convex and \(C^1\) on \(V\), with Lipschitz constant \(L_G\le2p\alpha^*(\bar y+1)\) on the ball of radius \(\bar y+1\). Cover the ball of radius \(\bar y\) in \(V\) by \(J\) balls \(B(z_j,\varepsilon)\) with \(\|z_j\|\le\bar y\) and \(\varepsilon\le1\), and let \(\theta_j=\nabla G(z_j)\), so \(\|\theta_j\|\le L_G\). By the Fenchel equality \(G(z_j)=\ip{\theta_j}{z_j}-G^*(\theta_j)\), every \(y\in B(z_j,\varepsilon)\) with \(\|y\|\le\bar y\) satisfies \(G(y)\le\ip{\theta_j}{y}-G^*(\theta_j)+2L_G\varepsilon\). Since \(\|P\bar Y_N\|\le\bar y\) and \(\ip{\theta_j}{P\bar Y_N}=\ip{\theta_j}{\bar Y_N}\) for \(\theta_j\in V\),
\[
 \E e^{NG(P\bar Y_N)}\le\sum_{j=1}^Je^{N(2L_G\varepsilon-G^*(\theta_j))}\big(\E e^{\ip{\theta_j}Y}\big)^N\le J\,e^{N(2L_G\varepsilon+S(p))},
\]
where \(S(p)=\sup_{\theta\in H}\big[\Lambda_Y(\theta)-\sum_\ell\|\theta_\ell\|^2/(4p\alpha_\ell)\big]\). Here we used \(G^*(\theta)=\sum_\ell\|\theta_\ell\|^2/(4p\alpha_\ell)\) for \(\theta\in V\). The number \(J\) depends on \(\varepsilon\), \(V_0\) and \(p\), but not on \(N\).

\emph{Limits.} Combining,
\[
 \limsup_N\frac1N\ln\E e^{NF(\bar Y_N)}\le\frac{S(p)+2L_G\varepsilon}p+\frac1q\ln\E e^{q\alpha^*\|(1-P)Y\|^2}.
\]
Let \(\varepsilon\to0\). Then let \(V_0\) increase along a sequence of finite-dimensional subspaces with dense union: \(\|(1-P)Y\|\to0\) pointwise and boundedly, so the last term tends to \(0\) by dominated convergence, while \(S(p)\) does not depend on \(V_0\). Finally let \(p\downarrow1\). Since \(|\Lambda_Y(\theta)|\le\bar y\|\theta\|\) and \(S(p)\ge S(1)\ge\Lambda_Y(0)=0\), every \(\theta\) whose functional value is at least \(-1\) for some \(p\le2\) lies in a fixed ball \(\|\theta\|\le R_0\). On that ball the \(p\)- and \(1\)-functionals differ by at most \((1-1/p)R_0^2/(4\min_\ell\alpha_\ell)\). Hence \(S(p)\to S(1)\), which is the claim. \qed

\subsection{Proof of Lemma~\ref{lem:closed-form}}\label{app:closed-form}

For a single spin with Hamiltonian \(-\Gamma X-gZ\), \(g\in\R\), the trace \(\Tr e^{\beta(\Gamma X+gZ)}=2\cosh(\beta\sqrt{\Gamma^2+g^2})\) has the path representation \(\cosh(\beta\Gamma)\sum_{s=\pm1}\langle\exp(\beta g\int_0^1s\sigma(t)\dd t)\rangle_{\beta\Gamma}\) \cite[Remark~B.2(iv), equation~(B.11)]{lrrs}, which equals \(2\cosh(a)\,\E_\nu e^{\beta gX}\). With \(\theta=\beta g\) this is the first claim. For \(\gamma\ge0\) the Gaussian identity \(e^{\gamma X^2}=\E_ge^{\sqrt{2\gamma}\,gX}\) and Fubini give
\[
 \E_\nu e^{\gamma X^2}=\frac{\E_g\cosh\sqrt{a^2+2\gamma g^2}}{\cosh a}.
\]
Differentiating in \(\gamma\) under \(\E_g\), which is justified by domination on compact \(\gamma\)-intervals, and setting \(2\gamma=\beta^2\), so that \(\sqrt{a^2+\beta^2g^2}=R\), gives \(\E_\nu[X^2e^{\beta^2X^2/2}]=\E_g[g^2\sinh R/R]/\cosh a\). Since \(\ip{\bar\psi}{\sigma\otimes\sigma}=\frac{\beta^2}2X^2\), dividing by \(\E_\nu e^{\beta^2X^2/2}=\E_g[\cosh R]/\cosh a\) gives the formula for \(\chib\). Continuity in \(\beta\) follows by dominated convergence. Finally \(|X|\le1\), with \(|X|<1\) on the event that the path has a jump. This event has \(\nu\)-probability \(1-1/\cosh a>0\), hence positive probability under the equivalent measure \(\mu_{\bar\psi}\), so \(\chib<1\). \qed

\subsection{Proof of Lemma~\ref{lem:gks}}\label{app:gks}

Fix \(t_1,\dots,t_4\in[0,1)\). For \(M\ge2\) let \(0=u_0<u_1<\dots<u_{n-1}<1\) enumerate \(\{k/M:0\le k<M\}\cup\{t_1,\dots,t_4\}\), and let \(\Delta_j=u_{j+1}-u_j\) with \(u_n=1\). Indices are taken modulo \(n\).

\emph{Grid law.} Without the parity conditioning, the sign of the Poisson path is a Markov chain that keeps its value over a time \(h\) with probability \((1+e^{-2ah})/2\). Its transition matrix is proportional to \(e^{K\sigma\sigma'}\) with \(\tanh K=e^{-2ah}\). Conditioning on an even number of jumps means that the value after the last gap returns to \(\sigma(0)\). Hence, under \(\nu\), the vector \((\sigma(u_j))_{0\le j<n}\) has law proportional to \(\prod_{j=0}^{n-1}\exp\big(K_j\sigma(u_j)\sigma(u_{j+1})\big)\), with \(K_j=\frac12\ln\coth(a\Delta_j)>0\).

\emph{Discretised tilt.} Let \(S_M(\sigma)=\sum_{j,k}\psi(u_j,u_k)\Delta_j\Delta_k\sigma(u_j)\sigma(u_k)\). Then \(|S_M|\le\|\psi\|_\infty\). Moreover \(S_M\to\ip\psi{\sigma\otimes\sigma}\) for every \(\sigma\in\mathcal D\) as \(M\to\infty\), because \(\psi\) is uniformly continuous and the step function \(t\mapsto\sigma(u_j)\), \(t\in[u_j,u_{j+1})\), differs from \(\sigma\) on a set of measure at most the number of jumps times \(1/M\). By dominated convergence, \(\E_\nu[\sigma(t_1)\cdots\sigma(t_m)e^{S_M}]/\E_\nu e^{S_M}\to\E_{\mu_\psi}[\sigma(t_1)\cdots\sigma(t_m)]\) for \(m\in\{2,4\}\). It therefore suffices to prove the inequalities for the measure on \(\{-1,1\}^n\) proportional to \(e^{S_M}\) times the grid law.

\emph{GKS.} Label the grid points by \(\Lambda_n=\{0,\dots,n-1\}\subset\mathbb Z\). Since \(\sigma^2=1\), the diagonal terms of \(S_M\) are constant, and the measure is
\[
 \nu_{\Lambda_n;K}(\omega)\propto\exp\Big(\sum_{C\subset\Lambda_n}K_C\,\omega_C\Big),\qquad\omega_C=\prod_{i\in C}\omega_i,
\]
with \(K_{\{j,k\}}=(\psi(u_j,u_k)+\psi(u_k,u_j))\Delta_j\Delta_k\) plus the sum of the \(K_l\) over the ring bonds \(\{l,l+1\}\) equal to \(\{j,k\}\), for \(j\ne k\). All other \(K_C\) vanish; in particular there are no single-site (field) terms. All coefficients are nonnegative. For such measures, with arbitrary nonnegative couplings on arbitrary subsets of a finite index set, the GKS inequalities \(\langle\omega_A\rangle\ge0\) and \(\langle\omega_A\omega_B\rangle\ge\langle\omega_A\rangle\langle\omega_B\rangle\) hold for all \(A,B\subset\Lambda_n\) \cite[Theorem~3.49]{fv}. This general form is due to Kelly and Sherman \cite{ks}, after Griffiths \cite{griffiths}, and the proof given in \cite[Section~3.8]{fv} is due to Ginibre \cite{ginibre}. A product of \(\sigma\) at repeated points reduces to \(\omega_A\) with \(A\) the set of points of odd multiplicity. This gives both inequalities at every \(M\), and they pass to the limit. \qed

\subsection{Proof of Lemma~\ref{lem:pz}}\label{app:pz}

Let \(A_N=p_N^{\ann}\) and \(\epsilon_N=N^{-1}\ln\E Z_N^2-2A_N\). Then \(\epsilon_N\ge0\) by the Cauchy--Schwarz inequality, and \(\limsup\epsilon_N\le0\) by hypothesis, so \(\epsilon_N\to0\). The Paley--Zygmund inequality \cite[equation~(6.15)]{lrrs} with parameter \(\frac12\) gives
\[
 \PP\big(Z_N\ge\tfrac12\E Z_N\big)\ge\frac14\frac{(\E Z_N)^2}{\E Z_N^2}=\frac14e^{-N\epsilon_N}.
\]
By the concentration inequality \cite[Lemma~C.2]{lrrs}, \(\PP(\ln Z_N>\E\ln Z_N+N\delta)\le2e^{-N\delta^2/(2\beta^2)}\) for every \(\delta>0\). For \(N\) large, \(\frac14e^{-N\epsilon_N}>2e^{-N\delta^2/(2\beta^2)}\), so some realisation satisfies \(\ln\E Z_N-\ln2\le\ln Z_N\le\E\ln Z_N+N\delta\). Thus \(p_N\ge A_N-N^{-1}\ln2-\delta\). Together with \(p_N\le A_N\) and \(\delta\downarrow0\), this gives \(p_N-A_N\to0\). \qed